\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Two scales of fluctuation for the range and its boundary in three dimensions},
  pdfauthor={Yiheng Fang}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Prob}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\cen}[1]{\overline{#1}}
\newcommand{\Acal}{\mathcal A}
\newcommand{\Gcal}{\mathcal G}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\diag}{diag}

\title{Two scales of fluctuation for the range and its boundary in three dimensions}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let \(V_n\) and \(B_n\) be the volume and the inner vertex boundary size
of the range of simple random walk on \(\Z^3\). For an explicit
coefficient \(a\) given by discrete capacities, we prove that
\(\Var(B_n-aV_n)\sim\tau^2 n\) with \(0<\tau^2<\infty\).
The centered volume and residual processes, normalized by
\(\sqrt{n\log n}\) and \(\sqrt n\), respectively, converge jointly
to independent Brownian motions in the Skorokhod \(J_1\) topology.
The key estimate concerns intersections of two independent ranges
thickened by finite sets. For paths of length at most \(m\), cancellation
of the squared capacities improves the second moment bound for a signed
sum of intersection sizes from \(O(m)\) to \(O(m^{3/4})\).
This estimate gives a functional limit for general finite linear
combinations with the same cancellation. For the boundary residual,
two local tours with equal volume and different boundary sizes give
strict positivity of the limiting variance.
\end{abstract}

\section{Introduction}

How much of the fluctuation of the boundary of a random walk range
can be recovered from its volume? In three dimensions the variance of
the volume grows as \(n\log n\). We show that subtracting a specific
multiple of the volume from the boundary size leaves a fluctuation
of order \(\sqrt n\). This fluctuation has a Brownian limit independent
of the Brownian motion describing the volume. The coefficient of the
subtraction comes from the probability that two independent paths
both meet a translate of a finite set.

\subsection{The boundary residual}

Let \(S=(S_j)_{j\ge0}\) be simple random walk started at \(0\) in
\(\Z^3\). Its increments are independent and uniform on
\(N=\{\pm e_1,\pm e_2,\pm e_3\}\), where the \(e_i\) are the coordinate
vectors. Write \(\Prob_x\) for the law started at \(x\) and
\(\Prob=\Prob_0\). For finite \(R\subset\Z^3\) set
\[
 V(R)=|R|,\qquad
 B(R)=|\{x\in R:x+N\not\subseteq R\}|.
\]
Write \(R_n=\{S_0,\ldots,S_n\}\), \(V_n=V(R_n)\) and \(B_n=B(R_n)\).
For a nonempty finite set \(A\subset\Z^3\) define
\[
 e_A(u)=\Prob_u(S_j\notin A\ \text{for all }j\ge1),\qquad
 c(A)=\sum_{u\in A}e_A(u),\qquad \gamma=c(\{0\}).
\]
Thus \(c\) is discrete capacity and \(\gamma\) is the escape
probability. Define
\begin{equation}\label{eq:a}
 a=\frac{1}{\gamma^2}
 \sum_{\varnothing\ne U\subseteq N}(-1)^{|U|+1}
 \bigl(c(U\cup\{0\})^2-c(U)^2\bigr)
\end{equation}
and put \(D(R)=B(R)-aV(R)\), \(D_n=D(R_n)\). Throughout,
\(\cen X=X-\E X\) and logarithms are natural.

\begin{theorem}\label{thm:main}
There is a constant \(\tau^2\in(0,\infty)\) such that
\begin{equation}\label{eq:variances}
 \lim_{n\to\infty}\frac{\Var(D_n)}{n}=\tau^2,\qquad
 \lim_{n\to\infty}\frac{\Var(V_n)}{n\log n}
 =\sigma^2=\frac{27\gamma^4}{2\pi^2}.
\end{equation}
In \(D([0,1],\R^2)\) with the Skorokhod \(J_1\) topology,
\begin{equation}\label{eq:main}
 \left(\frac{\cen V_{\lfloor nt\rfloor}}{\sqrt{n\log n}},
       \frac{\cen D_{\lfloor nt\rfloor}}{\sqrt n}\right)_{0\le t\le1}
 \quad\Longrightarrow\quad
 \bigl(\sigma W_1(t),\tau W_2(t)\bigr)_{0\le t\le1},
\end{equation}
where \(W_1,W_2\) are independent standard Brownian motions.
\end{theorem}

In particular, \eqref{eq:variances} makes \(a\) the unique real number
for which the residual variance is \(O(n)\). Indeed, for any
\(\alpha\in\R\), writing
\(B_n-\alpha V_n=D_n+(a-\alpha)V_n\) and using Cauchy--Schwarz gives
\[
 \lim_{n\to\infty}\frac{\Var(B_n-\alpha V_n)}{n\log n}
 =(a-\alpha)^2\sigma^2.
\]
The strict positivity in Theorem~\ref{thm:main} concerns the residual
and requires no sign condition on \(a\).

\subsection{Finite targets and the cancellation condition}

For a nonempty finite target \(A\) let
\[
 R-A=\{x-u:x\in R,\ u\in A\},\qquad V_A(R)=|R-A|.
\]
Thus \(V_A(R)\) counts translates \(x+A\) that meet \(R\).
The difference \(V_{U\cup\{0\}}(R)-V_U(R)\) counts the sites \(x\in R\)
for which every site in \(x+U\) is absent from \(R\). Inclusion--exclusion
over the missing neighbors gives
\begin{equation}\label{eq:boundary}
 B(R)=\sum_{\varnothing\ne U\subseteq N}(-1)^{|U|+1}
       \bigl(V_{U\cup\{0\}}(R)-V_U(R)\bigr).
\end{equation}
For a finite family \(\Acal\) of nonempty finite targets and real
coefficients \(b=(b_A)_{A\in\Acal}\), put
\[
 F_b(R)=\sum_{A\in\Acal}b_A V_A(R),\qquad
 m_2(b)=\sum_{A\in\Acal}b_A c(A)^2 .
\]
Since \(V=V_{\{0\}}\), equations \eqref{eq:a} and \eqref{eq:boundary}
express \(D\) as \(F_b\) with \(m_2(b)=0\).

\begin{theorem}\label{thm:finite}
Suppose \(m_2(b)=0\) and set \(F_n=F_b(R_n)\). Then
\[
 \lim_{n\to\infty}\frac{\Var(F_n)}n=\nu_b^2\in[0,\infty),
 \qquad
 \Cov(V_n,F_n)=o(n\sqrt{\log n}).
\]
The convergence \eqref{eq:main} holds with \(D\) replaced by \(F\)
and \(\tau\) by \(\nu_b\), allowing a zero second coordinate.
\end{theorem}

For arbitrary \(b\), subtracting \(\gamma^{-2}m_2(b)V\) from \(F_b\)
enforces the hypothesis of Theorem~\ref{thm:finite}. For example,
the leading covariance of any two such functionals is determined by
\begin{equation}\label{eq:rank}
 \lim_{n\to\infty}
 \frac{\Cov(F_b(R_n),F_{b'}(R_n))}{n\log n}
 =\frac{27}{2\pi^2}\,m_2(b)m_2(b').
\end{equation}
This follows by decomposing each functional into its volume term and
a residual of variance \(O(n)\).

\subsection{Related work}

Jain and Pruitt~\cite{JainPruitt} established classical fluctuation
results for the range of transient random walk. For the inner vertex
boundary, Asselah and Schapira~\cite[Theorem~1.5 and Proposition~1.7]{AsselahSchapira}
proved \(cn\le\Var(B_n)\le Cn\log n\) in dimension three. Their
Theorem~1.8 gives a central limit theorem for the boundary in dimensions
at least four.

The rank-one expression \eqref{eq:rank} and a correction of order \(n\)
appear in the covariance expansion of van Wijland and
Hilhorst~\cite[Eq.~(4.15)]{vanWijlandHilhorst} for local observables
of the occupied set. Their coefficient \(m_2\) agrees with the one above.
Indeed, writing a hit indicator as one minus the vacancy indicator
gives vacancy coefficient \(-b_A\). For the walk Green function \(G\),
the matrix \(\Gcal_A=(G(u-v))_{u,v\in A}\) satisfies
\begin{equation}\label{eq:capacity}
 \ind^{\mathsf T}\Gcal_A^{-1}\ind=c(A),
\end{equation}
as verified in Section~\ref{sec:green}. Substitution in
\cite[Eqs.~(3.4) and~(4.5)]{vanWijlandHilhorst} gives \(m_2(b)\).
In particular \eqref{eq:a} is the ratio of their coefficients for
the inner vertex boundary and the volume. The question at the next
scale is whether the remaining fluctuation is nondegenerate and how
it evolves jointly with the volume.

In the continuum, Cs\'aki and Hu~\cite[Theorem~1.1]{CsakiHu}
obtained a common Brownian approximation for three-dimensional
Wiener sausages. For planar random walk sausages, see Baccara and
Ishak~\cite{BaccaraIshak}. We give a direct proof on the lattice,
including the computation of the range variance constant.

\subsection{Outline of the proof}

When two pieces of the walk are joined, the loss of additivity of
\(V_A\) is an intersection size. After translating the joining point
to zero and reversing the first piece, the two ranges are independent.
In Proposition~\ref{prop:two} we approximate
the probability of hitting two translates by a kernel independent of
their shapes, multiplied by the product of their capacities. The
approximation holds in the joint \(\ell^2\) norm of the two locations.
Applying it to both paths produces the squared capacities.
Corollary~\ref{cor:cancel} then shows that under
\(m_2(b)=0\) the loss for \(F_b\) has \(L^2\) norm \(O(m^{3/8})\)
for pieces of length at most \(m\). The saving over \(m^{1/2}\)
is summable over dyadic scales.

Section~\ref{sec:variance} uses this estimate to obtain the variance
limit and proves positivity for \(D\) by changing two holes inside
a cube. Section~\ref{sec:range} computes the range variance and bounds
its covariance with a residual by conditioning on a fixed block of
increments. Section~\ref{sec:limit} proves the joint limit using
independent blocks and fourth moment estimates.

\section{Green functions and intersections}\label{sec:green}

Write \(p_j(x)=\Prob(S_j=x)\), \(G_m=\sum_{j=0}^m p_j\),
\(G=G_\infty\), and \(w(x)=(1+|x|)^{-1}\), with Euclidean length
\(|\cdot|\). We use \(\ell^p\) for counting measure and
\(\|\cdot\|_p\) for the probability norm. Constants denoted by \(C\)
may change from line to line and may depend on the fixed targets,
coefficients and moment orders. We use
\(\|\cen X\|_2\le\|X\|_2\) and \(\|\cen X\|_4\le2\|X\|_4\).

\begin{lemma}\label{lem:green}
For \(j,m\ge0\),
\begin{align}
 \|p_j\|_{\ell^\infty}&\le C(j+1)^{-3/2},&
 \|p_j\|_{\ell^2}&\le C(j+1)^{-3/4},&
 \|G_m\|_{\ell^2}&\le C(m+1)^{1/4}.\label{eq:heat}
\end{align}
For every fixed \(v\in\Z^3\),
\begin{equation}\label{eq:shift}
 \sup_{m\ge0}\|G_m(\cdot+v)-G_m\|_{\ell^2}<\infty,\qquad
 G(x)\sim\frac{3}{2\pi |x|}\quad (|x|\to\infty).
\end{equation}
In particular \(G\le Cw\) and \(\gamma=1/G(0)>0\).
\end{lemma}

\begin{proof}
On the torus with measure \(d\mu=(2\pi)^{-3}d\theta\), the increment
characteristic function is
\(\phi(\theta)=\frac13\sum_{i=1}^3\cos\theta_i\).
The only points with \(|\phi|=1\) are \(0\) and \((\pi,\pi,\pi)\).
If \(d\) is the distance to this pair, Taylor expansion there and
compactness elsewhere give \(1-|\phi|\ge c d^2\). Fourier inversion
yields
\[
 \sup_x p_j(x)\le\int e^{-cjd^2}\,d\mu\le C(j+1)^{-3/2}.
\]
Since \(\sum_x p_j(x)=1\), this bounds \(\|p_j\|_{\ell^2}^2\) as
well. Summing the resulting \(\ell^2\) norms gives the last bound in
\eqref{eq:heat}. In particular the walk is transient. Restarting at
returns to zero gives a geometric number of visits, including time
zero, with mean \(G(0)=1/\gamma\).

The Fourier transform of \(G_m\) is bounded in absolute value by
\(2/(1-\phi)\). This majorant is integrable and becomes square
integrable after multiplication by \(e^{iv\cdot\theta}-1\).
Parseval's identity gives the shift bound. Dominated convergence
identifies \(G(x)\) with the Fourier coefficient of \((1-\phi)^{-1}\)
at \(x\).

To compute the coefficient asymptotically, let \(r=|\theta|\) and take
a smooth radial cutoff \(\chi(r)\) supported in \(r<\pi\) and equal to
one near zero. Subtract \(6\chi(r)/r^2\) from \((1-\phi)^{-1}\).
Since \(1-\phi=r^2/6+O(r^4)\) with gradient error \(O(r^3)\),
the remainder is bounded near zero with first derivatives \(O(r^{-1})\).
Integrate by parts in a coordinate with \(|x_i|\ge |x|/\sqrt3\).
The boundary term on a shrinking sphere about zero vanishes, and the
Riemann--Lebesgue lemma applied to the derivatives gives a remainder
\(o(|x|^{-1})\). Spherical integration gives the coefficient of the
subtracted function as
\[
 \frac{3}{\pi^2|x|}\int_0^\infty
        \chi(r)\frac{\sin(|x|r)}{r}\,dr .
\]
The integral tends to \(\pi/2\) by the Dirichlet integral and
integration by parts on the removed tail.
\end{proof}

The Fourier representation in Lemma~\ref{lem:green} also yields
\eqref{eq:capacity}. Starting at any \(u\in A\) and
summing over the time and site of the last visit to \(A\) gives
\(\Gcal_A e_A=\ind\), with \(e_A\) restricted to \(A\).
For a nonzero real vector \((z_u)_{u\in A}\),
\[
 z^{\mathsf T}\Gcal_A z
 =\int \frac{\big|\sum_{u\in A}z_u e^{iu\cdot\theta}\big|^2}
                   {1-\phi(\theta)}\,d\mu(\theta)>0
\]
by orthogonality and positivity of the density. Thus \(\Gcal_A\)
is invertible, and summing the entries of \(e_A\) proves the identity.

Let \(S'\) be an independent copy of \(S\) with range \(R'_\ell\),
where \(\ell=\infty\) is allowed. Set
\[
 I_{m,\ell}(A)=|(R_m-A)\cap(R'_\ell-A)|.
\]
We first bound all moments in terms of just one of the two lengths.

\begin{lemma}\label{lem:intersection}
For \(m<\infty\), \(0\le\ell\le\infty\) and integer \(r\ge1\),
\begin{equation}\label{eq:intersection}
 \|I_{m,\ell}(A)\|_r\le C_r\sqrt{m+1}.
\end{equation}
\end{lemma}

\begin{proof}
We will use
\begin{equation}\label{eq:conv}
 \sup_{z\in\Z^3}\sum_x G_m(x)w(x-z)\le C\sqrt{m+1}.
\end{equation}
With \(p_j\) in place of \(G_m\), the ball
\(|x-z|\le\sqrt{j+1}\) contributes at most
\(C(j+1)^{-3/2}(j+1)\) by \eqref{eq:heat} and summation over shells.
The complement contributes at most \((j+1)^{-1/2}\).
Summing over \(j\) proves \eqref{eq:conv}.

For \(d\in\Z^3\) define
\[
 J_d=\sum_{i=0}^m\sum_{j\ge0}\ind_{\{S_i=S'_j+d\}}.
\]
We have \(I_{m,\ell}(A)\le\sum_{u,v\in A}J_{u-v}\). In the
expansion of \(\E J_d^r\), order each walk's times separately,
overcounting ties. Label the common positions \(x_1,\ldots,x_r\)
in time order along \(S\), and let \(y_i=x_{\pi(i)}\) give their
order along \(S'+d\). Set \(x_0=0\) and \(y_0=d\). For each of
at most \((r!)^2\) pairs of orders the Markov property gives the bound
\[
 C^r\sum_{x_1,\ldots,x_r}
       \prod_{i=1}^r G_m(x_i-x_{i-1})w(y_i-y_{i-1}).
\]
Indeed, we have summed each time gap independently up to \(m\) for
the first path and up to infinity for the second, using \(G\le Cw\).

If \(x_r\) is last in the second order, \eqref{eq:conv} sums it out
at cost \(C\sqrt{m+1}\). Otherwise let \(u\) and \(v\) be its
predecessor and successor in that order, allowing \(u=d\). The
triangle inequality gives
\[
 w(x_r-u)w(x_r-v)
 \le w(u-v)\bigl(w(x_r-u)+w(x_r-v)\bigr).
\]
Now \eqref{eq:conv} again removes \(x_r\) at cost \(C\sqrt{m+1}\),
leaving the factor \(w(u-v)\) between its former neighbors.
In either case we recover the same product with one fewer variable.
Iteration gives \(\E J_d^r\le C_r(m+1)^{r/2}\), uniformly in \(d\).
Summing the norms over \(u,v\in A\) proves the lemma.
\end{proof}

\section{Hitting two targets and cancellation}

For a translate \(x+A\) define the first entrance time and its
distribution by
\[
 \begin{aligned}
 T_A(x)&=\inf\{i\ge0:S_i\in x+A\},\\
 H_m^A(x)&=\Prob(T_A(x)\le m)=\Prob(x\in R_m-A),\\
 f_i^A(x,u)&=\Prob(T_A(x)=i,\ S_i=x+u),\qquad u\in A .
 \end{aligned}
\]
The following approximation has a bounded error despite the growth
of \(\|G_m\|_{\ell^2}\).

\begin{lemma}\label{lem:one}
Uniformly in \(m\ge0\),
\begin{equation}\label{eq:one}
 \|H_m^A-c(A)G_m\|_{\ell^2}\le C,\qquad
 \|H_m^A\|_{\ell^2}\le C(m+1)^{1/4}.
\end{equation}
\end{lemma}

\begin{proof}
Put \(e_{A,k}(u)=\Prob_u(S_j\notin A,\ 1\le j\le k)\).
Decomposition at the last visit through time \(m\) gives
\[
 H_m^A(x)=\sum_{u\in A}\sum_{i=0}^m p_i(x+u)e_{A,m-i}(u).
\]
A union bound over times \(j>k\) and \eqref{eq:heat} show that
\(0\le e_{A,k}(u)-e_A(u)\le C(k+1)^{-1/2}\).
Replacing \(e_{A,m-i}\) by \(e_A\) therefore costs in \(\ell^2\) at most
\[
 C\sum_{i=0}^m (i+1)^{-3/4}(m-i+1)^{-1/2}
 \le C(m+1)^{-1/4},
\]
where we split the sum at \(m/2\). The result of the replacement is
\(\sum_{u\in A} e_A(u)G_m(x+u)\). Removing the shifts by
\eqref{eq:shift} proves the first bound, and \eqref{eq:heat}
then gives the second.
\end{proof}

For a pair of targets \(A,A'\) write
\begin{align*}
 Q_m^{A,A'}(x,y)&=\Prob(T_A(x)\le m,\ T_{A'}(y)\le m),\\
 K_m(x,z)&=\sum_{\substack{i,j\ge0\\i+j\le m}} p_i(x)p_j(z),\\
 L_m(x,y)&=K_m(x,y-x)+K_m(y,x-y).
\end{align*}
The two terms in \(L_m\) correspond to the two possible orders of
visitation. We retain the constraint on the sum of the two times.

\begin{proposition}\label{prop:two}
In \(\ell^2(\Z^3\times\Z^3)\),
\begin{equation}\label{eq:two}
 \|L_m\|_{\ell^2}\le C(m+1)^{1/2},\qquad
 \|Q_m^{A,A'}-c(A)c(A')L_m\|_{\ell^2}\le C(m+1)^{1/4}.
\end{equation}
\end{proposition}

\begin{proof}
Set \(z=y-x\). The change from \((x,y)\) to \((x,z)\) preserves
counting measure. The first estimate follows from
\(K_m(x,z)\le G_m(x)G_m(z)\) and \eqref{eq:heat}.

Let \(E_{12}\) be the event of visits to \(x+A\) and \(y+A'\)
at some times \(0\le i\le j\le m\), respectively.
The first entrance into \(x+A\) can always serve as the first visit
in this ordering. The strong Markov property gives
\[
 \Prob(E_{12})=\sum_{i=0}^m\sum_{u\in A}
       f_i^A(x,u) H_{m-i}^{A'}(z-u).
\]
Replace the last factor by \(c(A')G_{m-i}(z)\). By \eqref{eq:one}
and \eqref{eq:shift} its error has bounded \(\ell^2_z\) norm.
Since \(f_i^A(x,u)\le p_i(x+u)\), the joint error is at most
\(C\sum_{i=0}^m\|p_i\|_{\ell^2}\le C(m+1)^{1/4}\).
Expanding \(G_{m-i}\) now permits a second use of the one-target
estimate, Lemma~\ref{lem:one}. In fact,
\begin{align*}
 \sum_{i=0}^m\sum_{u\in A} f_i^A(x,u)G_{m-i}(z)
 &=\sum_{j=0}^m p_j(z)\sum_{i=0}^{m-j}\sum_{u\in A} f_i^A(x,u)\\
 &=\sum_{j=0}^m p_j(z) H_{m-j}^A(x).
\end{align*}
Replacing \(H_{m-j}^A\) by \(c(A)G_{m-j}\) costs at most
\(C\sum_{j=0}^m\|p_j\|_{\ell^2}\) in the joint norm.
This gives \(c(A)c(A')K_m(x,y-x)\) for the first order.
Exchanging the targets gives the other term for the event \(E_{21}\).

It remains to control double counting in \(E_{12}\cup E_{21}\).
If the first hit of \(x+A\) occurs no later than the first hit of
\(y+A'\), the visits witnessing \(E_{21}\) together with that first
hit give the order \(A,A',A\). Otherwise one obtains \(A',A,A'\).
All inequalities between visit times are weak, so this also covers
intersecting translates and simultaneous hits. From any point of one
target, the probability of hitting the other, including at time zero,
is at most \(Cw(z)\). This follows by summing \(G\) over the possible
destinations and using the bounded offsets. Applying the strong
Markov property twice, with each new search starting at the preceding
hit, gives
\[
 \Prob(E_{12}\cap E_{21})
 \le C\bigl(H_m^A(x)+H_m^{A'}(y)\bigr)w(y-x)^2.
\]
The right side has joint norm at most \(C(m+1)^{1/4}\) by
\eqref{eq:one} and \(\sum_z w(z)^4<\infty\). Subtracting this
intersection completes the proof.
\end{proof}

\begin{corollary}\label{cor:cancel}
Use the same two independent paths for every \(A\in\Acal\).
If \(m_2(b)=0\) and \(M=1+\max(m,\ell)<\infty\), then
\begin{equation}\label{eq:cancel}
 \E\left[\left(\sum_{A\in\Acal} b_A I_{m,\ell}(A)\right)^2\right]
 \le C M^{3/4}.
\end{equation}
\end{corollary}

\begin{proof}
Sum over the two common locations \(x,y\) for the targets \(A,A'\).
Independence of the two paths and \eqref{eq:two} give
\begin{align*}
 \E[I_{m,\ell}(A) I_{m,\ell}(A')]
 &=\langle Q_m^{A,A'},Q_\ell^{A,A'}\rangle\\
 &=c(A)^2 c(A')^2\langle L_m,L_\ell\rangle+O(M^{3/4}).
\end{align*}
Indeed a product of one leading term and one error is bounded by
\(CM^{1/2}M^{1/4}\), and two errors give \(O(M^{1/2})\).
After multiplication by \(b_A b_{A'}\) and summation, the coefficient
of the common inner product is \(m_2(b)^2=0\).
\end{proof}

\section{The residual variance}\label{sec:variance}

Fix \(F=F_b\) with \(m_2(b)=0\). For any translation-invariant
functional \(U\) of a finite set and integers \(0\le s\le u\le t\),
write
\[
 U[s,t]=U(\{S_s,\ldots,S_t\}),\qquad
 \Delta U[s,u,t]=U[s,u]+U[u,t]-U[s,t].
\]
Write \(U_m=U[0,m]\). Translating by \(-S_s\) shows that \(U[s,t]\)
is a function of the increments indexed by \((s,t]\).
In particular, adjacent blocks give independent variables even though
the paths share an endpoint.

The loss \(\Delta V_A[s,u,t]\) counts common sites in the two
translated ranges obtained by subtracting \(A\). Move the common
endpoint \(S_u\) to zero and reverse the first path segment. By
symmetry and independence of the increments,
\[
 \bigl(\Delta V_A[s,u,t]\bigr)_{A\in\Acal}
 \quad\stackrel{\mathrm{law}}{=}\quad
 \bigl(I_{u-s,t-u}(A)\bigr)_{A\in\Acal}.
\]
We apply the cancellation estimate \eqref{eq:cancel} to \(F\).
For fourth moments we use \eqref{eq:intersection} with the shorter
piece first. Together these bounds give
\begin{align}
 \|\Delta F[s,u,t]\|_2
   &\le C(1+t-s)^{3/8},\label{eq:loss2}\\
 \|\Delta U[s,u,t]\|_4
   &\le C\sqrt{1+\min(u-s,t-u)},\qquad U=V,F .
   \label{eq:loss4}
\end{align}

\subsection{Approximation by independent blocks}

For a dyadic integer \(h\) with \(1\le h\le n\) set
\[
 A_{n,h}=\sum_{j=0}^{\lfloor n/h\rfloor-1}
            \cen{F[jh,(j+1)h]}.
\]

\begin{lemma}\label{lem:dyadic}
For all such \(n,h\),
\begin{equation}\label{eq:blocks}
 \|\cen F_n-A_{n,h}\|_2\le C\sqrt n\,h^{-1/8}+Ch.
\end{equation}
Consequently \(\|\cen F_n\|_2/\sqrt n\) converges to a finite
limit \(\nu_b\ge0\).
\end{lemma}

\begin{proof}
Include a final shorter block if necessary. Its centered norm is at
most \(Ch\), since \(|F(R)|\le |R|\sum_A |b_A|\,|A|\).
Pair consecutive blocks from the left and merge each pair, carrying
an unpaired last block forward. Iterate until one block remains.
Before round \(j\ge1\) every block has length \(d=2^{j-1}h\) except
possibly the last, whose length is at most \(d\). This follows by
induction whether or not the last block was paired in the preceding
round. Each pair uses a full left block, so there are at most \(n/d\)
mergers in this round.

The centered losses in one round are independent. Each has norm
at most \(Cd^{3/8}\) by \eqref{eq:loss2}. Hence their sum has norm
at most \(C(n/d)^{1/2}d^{3/8}=C\sqrt n\,d^{-1/8}\).
Adding these bounds over the rounds proves \eqref{eq:blocks}.

Independence gives
\(\|A_{n,h}\|_2=\sqrt{\lfloor n/h\rfloor}\,\|\cen F_h\|_2\).
The reverse triangle inequality, first with \(h\) fixed, gives
\begin{equation}\label{eq:rate}
 \limsup_{n\to\infty}
 \left|\frac{\|\cen F_n\|_2}{\sqrt n}
       -\frac{\|\cen F_h\|_2}{\sqrt h}\right|\le Ch^{-1/8}.
\end{equation}
Taking \(h=1\) in \eqref{eq:rate} gives boundedness. The upper and lower limits differ
by at most \(2Ch^{-1/8}\) for every dyadic \(h\), proving convergence.
\end{proof}

\subsection{Two tours of equal volume}

We now specialize to \(F=D\) and denote the limit in
Lemma~\ref{lem:dyadic} by \(\tau\). To prove positivity, we change
the separation of two unvisited sites inside a fixed cube. Both
the duration of the path and its contribution to volume will be
preserved.

\begin{lemma}\label{lem:positive}
The limiting variance \(\tau^2\) is strictly positive.
\end{lemma}

\begin{proof}
Let \(Q=[-4,4]^3\cap\Z^3\), \(o=(-4,0,0)\), and put
\[
 H_0=\{0,e_1\},\qquad H_1=\{0,2e_1+e_2\},\qquad H=H_0\cup H_1 .
\]
Each graph \(Q\setminus H_i\) is connected. The slabs of positive
and negative third coordinate are joined by the intact column through
\(o\), and every remaining middle-layer site touches a slab.
For each graph choose a spanning tree and traverse it from \(o\)
and back, once in each direction along every edge. The resulting
increment words \(w_0,w_1\) have the same length \(L=2(|Q|-3)\)
and zero displacement. Their ranges from \(o\) are
\(Q\setminus H_0\) and \(Q\setminus H_1\).

For every finite \(E\) disjoint from \(H\), the sets
\(E\cup(Q\setminus H_i)\) have equal volume, and
\begin{equation}\label{eq:tour}
 D\bigl(E\cup(Q\setminus H_1)\bigr)
 -D\bigl(E\cup(Q\setminus H_0)\bigr)=2.
\end{equation}
Indeed, the holes and all their neighbors are strictly inside \(Q\),
so the surface and exterior contributions are fixed. In the interior
the boundary consists of the present neighbors of the holes.
Two adjacent holes have ten such neighbors, since they have no
common neighbor by parity. Two holes at graph distance three have
twelve, since they are nonadjacent and have no common neighbor.

Split the increments into complete blocks of length \(L\) and a
possible tail. Mark each block whose word is \(w_0\) or \(w_1\).
Reveal which blocks are marked, all unmarked words, and the tail.
Given the resulting \(\sigma\)-field \(\mathcal F\), the choices
in the marked blocks are independent fair bits. All block starts
are known because both tours close. For a marked block \(j\), let
\(Q_j,H_j^*\) be the translates of \(Q,H\) taking \(o\) to its start.
Call \(j\) good if the other blocks and the tail avoid \(H_j^*\)
for every possible choice of the marked bits. Goodness is
\(\mathcal F\)-measurable.

By \eqref{eq:tour}, changing a good bit from zero to one increases
\(D_n\) by two for every configuration of the other bits.
Conditionally on \(\mathcal F\) and the marked bits that are not
good, \(D_n\) is therefore a constant plus twice the sum of the
good bits. Its conditional variance equals the number of good blocks.

To lower bound this number, set
\[
 q=\Prob_o(S_k\notin Q\ \text{for all }k\ge1).
\]
We have \(q>0\). Indeed, consecutive steps in direction \(-e_1\)
can reach a site \(z\) with \(\sum_{x\in Q}G(x-z)<1/2\) by
\eqref{eq:shift}. From there the probability of hitting \(Q\) is
less than \(1/2\).
For a given complete block \(j\), consider the event that it is
marked and that both the reversed past and the forward future avoid
\(Q_j\) at positive times within their respective lengths.
Its probability is at least \(2\cdot6^{-L}q^2\), by independence of
the three sets of increments, symmetry, and the common zero
displacement.

On this event the actual other ranges intersect \(Q_j\) at most at
its root. Suppose the cube of another marked block contained some
\(x\in H_j^*\). At least three neighbors of \(x\) would lie in that
cube, even if \(x\) were a corner. Since the actual tour omits only
two sites, at least one such neighbor would be visited. All these
neighbors lie in \(Q_j\) away from its root, a contradiction.
Thus the alternative tours also avoid \(H_j^*\), and \(j\) is good.
The law of total variance gives
\[
 \Var(D_n)\ge \E[\#\{\text{good blocks}\}]
 \ge \lfloor n/L\rfloor\,2\cdot6^{-L}q^2.
\]
Division by \(n\) and Lemma~\ref{lem:dyadic} prove the claim.
\end{proof}

\section{Range variance and mixed covariance}\label{sec:range}

\subsection{The range constant}

We derive the classical range constant in the normalization of
Theorem~\ref{thm:main}. Counting last visits on the infinite path
produces a stationary sequence whose covariance can be summed in space.

\begin{lemma}\label{lem:range}
As \(n\to\infty\),
\(\Var(V_n)\sim 27\gamma^4 n\log n/(2\pi^2)\).
\end{lemma}

\begin{proof}
Set
\[
 Z_i=\ind_{\{S_j\ne S_i\ \text{for all }j>i\}},\qquad
 M_n=\sum_{i=0}^{n-1} Z_i.
\]
The sequence \((Z_i)\) is stationary by independence and identical
distribution of the increments, and \(\E Z_i=\gamma\).
By transience, each site of \(R_n\) has a last visit. It contributes
to \(M_n\) exactly when this visit precedes \(n\).
Thus \(V_n-M_n\) counts the sites common to \(R_n\) and
\(\{S_n,S_{n+1},\ldots\}\). Reversing the past at \(S_n\) and using
Lemma~\ref{lem:intersection} with \(\ell=\infty\) gives
\begin{equation}\label{eq:last}
 \|V_n-M_n\|_2\le C\sqrt{n+1}.
\end{equation}

Write \(h(x)=\Prob_0(S_j=x\ \text{for some }j\ge0)=\gamma G(x)\),
where the equality follows by restarting at the first hit.
For \(x\ne0\), the probability of avoiding \(\{0,x\}\) at all positive
times is the same from either member by the reflection \(y\mapsto x-y\).
Last exit from the pair shows that this probability equals
\((G(0)+G(x))^{-1}=\gamma/(1+h(x))\).

For \(k\ge1\) set
\[
 q_k(x)=\Prob(S_k=x,\ S_j\ne0\ \text{for }1\le j\le k).
\]
On the event defining \(q_k(x)\), the conditional probability of
\(Z_0 Z_k=1\) is the escape probability from the pair, while that of
\(Z_0=1\) is \(1-h(x)\). Hence
\begin{align}
 r_k:=\Cov(Z_0,Z_k)
 &=\gamma\sum_{x\ne0}q_k(x)
   \left(\frac{1}{1+h(x)}-(1-h(x))\right)\notag\\
 &=\gamma\sum_{x\ne0}q_k(x)\frac{h(x)^2}{1+h(x)} .
 \label{eq:rk}
\end{align}
For \(x\ne0\) the visits to \(x\) after the first positive return
to zero contribute \((1-\gamma)G(x)\) in expectation. Subtracting
from \(G(x)\) yields \(\sum_{k\ge1}q_k(x)=\gamma G(x)\).

Sum \eqref{eq:rk} over \(1\le k\le n\). The region \(|x|>\sqrt n\)
contributes \(O(1)\), since \(h(x)^2\le C/n\) there and
\(\sum_x q_k(x)\le1\). On the complementary ball, extending the time
sum to infinity incurs an error bounded by
\[
 C\sum_{|x|\le\sqrt n}w(x)^2\sum_{k>n}\|p_k\|_{\ell^\infty}
 \le Cn^{-1/2}\sum_{|x|\le\sqrt n}w(x)^2\le C .
\]
Replacing \(1/(1+h(x))\) by \(1\) then costs at most
\(C\sum_x w(x)^4\). We obtain
\begin{equation}\label{eq:sumr}
 \sum_{k=1}^n r_k
 =\gamma^4\sum_{0<|x|\le\sqrt n}G(x)^3+O(1)
 \sim\frac{27\gamma^4}{4\pi^2}\log n .
\end{equation}
Indeed,
\(\sum_{0<|x|\le R}|x|^{-3}=4\pi\log R+O(1)\) by comparison
with the integral over unit cubes, with error \(O(|x|^{-4})\)
per cube for \(|x|\ge2\) and bounded error on the outer shell.
The relative error in \eqref{eq:shift} is arbitrarily small off a
fixed ball, giving the constant in \eqref{eq:sumr}.

Stationarity now yields
\[
 \Var(M_n)=n\Var(Z_0)+2\sum_{j=1}^{n-1}\sum_{k=1}^j r_k
 \sim \frac{27\gamma^4}{2\pi^2}n\log n .
\]
The centered norms of \(M_n\) and \(V_n\) differ by \(O(\sqrt n)\)
by \eqref{eq:last}.
\end{proof}

\subsection{Conditioning on a fixed block}

The variance estimates alone give \(\Cov(V_n,F_n)=O(n\sqrt{\log n})\).
To improve this bound we first estimate how much the increments in a
single fixed block can change the expected volume of the whole path.

\begin{lemma}\label{lem:conditional}
Let \(\mathcal B\) be generated by the increments indexed by
\((s,s+h]\), where \(0\le s\le s+h\le n\) and \(h\ge1\).
Then
\begin{equation}\label{eq:conditional}
 \|\E[\cen V_n\mid\mathcal B]\|_\infty\le C_h
\end{equation}
uniformly in \(n\) and \(s\).
\end{lemma}

\begin{proof}
Put \(d=S_{s+h}-S_s\) and \(\ell=n-s-h\). Relative to \(S_s\),
the reversed past and the future after the block are conditionally
independent walks of lengths \(s,\ell\) starting at \(0,d\).
With \(g_m=H_m^{\{0\}}\) and \(T_dg(x)=g(x-d)\), their union has
conditional expected size
\[
 \E V_s+\E V_\ell-C_{s,\ell}(d),\qquad
 C_{s,\ell}(d)=\langle g_s,T_dg_\ell\rangle .
\]
Including the intervening block adds at most \(h+1\) sites. By
\eqref{eq:one} and \eqref{eq:shift},
\[
 \|T_dg_m-g_m\|_{\ell^2}
 \le 2\|g_m-\gamma G_m\|_{\ell^2}
       +\gamma\|T_dG_m-G_m\|_{\ell^2}\le C_h
\]
uniformly in \(m\) and the finitely many displacements \(|d|\le h\).
Reflection makes both \(g_s\) and \(g_\ell\) even. Consequently
\(C_{s,\ell}(-d)=C_{s,\ell}(d)\), and expanding the inner product gives
\[
 2\bigl(C_{s,\ell}(0)-C_{s,\ell}(d)\bigr)
 =\langle T_dg_s-g_s,T_dg_\ell-g_\ell\rangle .
\]
Cauchy--Schwarz bounds the right side by a constant depending only on
\(h\). Thus \(\E[V_n\mid\mathcal B]\) lies within \(C_h\) of the
deterministic number \(\E V_s+\E V_\ell-C_{s,\ell}(0)\).
Averaging and using the triangle inequality proves \eqref{eq:conditional}.
\end{proof}

\begin{proposition}\label{prop:mixed}
For \(F=F_b\) with \(m_2(b)=0\),
\(\Cov(V_n,F_n)=o(n\sqrt{\log n})\).
\end{proposition}

\begin{proof}
Fix a dyadic \(h\). Each summand \(Z=\cen{F[s,s+h]}\) in \(A_{n,h}\)
is measurable with respect to the corresponding \(\mathcal B\) and
satisfies \(|Z|\le C(h+1)\). Hence Lemma~\ref{lem:conditional} gives
\[
 |\E[Z\cen V_n]|=|\E[Z\,\E[\cen V_n\mid\mathcal B]]|\le C_h.
\]
Summing yields \(|\Cov(V_n,A_{n,h})|\le C_h n\).
Using Cauchy--Schwarz, \eqref{eq:blocks} and Lemma~\ref{lem:range},
for \(n\ge\max(h,2)\) we obtain
\begin{align*}
 \frac{|\Cov(V_n,F_n)|}{n\sqrt{\log n}}
 &\le \frac{C_h}{\sqrt{\log n}}+
   \frac{\|\cen V_n\|_2\,\|\cen F_n-A_{n,h}\|_2}{n\sqrt{\log n}}\\
 &\le \frac{C_h}{\sqrt{\log n}}
     +C\left(h^{-1/8}+\frac{h}{\sqrt n}\right).
\end{align*}
Take \(n\to\infty\) at fixed \(h\), then let \(h\to\infty\) through
dyadic integers.
\end{proof}

\section{Joint functional convergence}\label{sec:limit}

Continue to take \(F=F_b\) with \(m_2(b)=0\). For \(n\ge2\) let
\[
 X_n(t)=\left(\frac{\cen V_{\lfloor nt\rfloor}}{\sqrt{n\log n}},
              \frac{\cen F_{\lfloor nt\rfloor}}{\sqrt n}\right),
 \qquad 0\le t\le1 .
\]
We first obtain bounds at the two natural scales
\(s_V(m)=\sqrt{m\log(2m)}\) and \(s_F(m)=\sqrt m\) for \(m\ge1\).

\begin{lemma}\label{lem:fourth}
For \(U=V,F\), \(m\ge1\), and integers \(0\le i<j\),
\begin{equation}\label{eq:fourth}
 \|\cen U_m\|_4\le C s_U(m),\qquad
 \|\cen U_j-\cen U_i\|_4\le C s_U(j-i).
\end{equation}
\end{lemma}

\begin{proof}
Lemmas~\ref{lem:dyadic} and~\ref{lem:range} give
\(\|\cen U_m\|_2\le C s_U(m)\). For the first fourth moment bound
we induct on \(m\) with constant \(K\). For \(m\ge2\) let
\(p=\lfloor m/2\rfloor\), \(q=m-p\), \(X=\cen{U[0,p]}\) and
\(Y=\cen{U[p,m]}\). Independence and centering give
\begin{align*}
 \E(X+Y)^4
 &=\E X^4+\E Y^4+6\E X^2\,\E Y^2\\
 &\le K^4\bigl(s_U(p)^4+s_U(q)^4\bigr)+C_1s_U(m)^4 .
\end{align*}
The second moment bounds make \(C_1\) independent of \(K\). Since
\(1/3\le p/m\le1/2\),
\[
 \frac{s_U(p)^4+s_U(q)^4}{s_U(m)^4}
 \le\frac{p^2+q^2}{m^2}\le\frac59.
\]
By \eqref{eq:loss4} the centered loss has fourth norm at most
\(C_2s_U(m)\). Hence
\[
 \|\cen U_m\|_4
 \le\bigl[(5K^4/9+C_1)^{1/4}+C_2\bigr]s_U(m).
\]
The bracket divided by \(K\) tends to \((5/9)^{1/4}<1\).
Choose \(K\) large enough for the induction and for \(m=1\).
Finally,
\[
 \cen U_j-\cen U_i=\cen{U[i,j]}-\cen{\Delta U[0,i,j]} .
\]
Apply the first bound to the block and \eqref{eq:loss4} to the loss,
using \(1+\min(i,j-i)\le2(j-i)\).
\end{proof}

\subsection{Tightness}

Let \(\widetilde X_n\) interpolate \(X_n\) linearly on the mesh \(1/n\).
By \eqref{eq:fourth} and \(\log(2n)\le2\log n\),
\[
 \E|X_n(j/n)-X_n(i/n)|^4\le C\bigl((j-i)/n\bigr)^2
 \qquad(0\le i<j\le n).
\]
For \(u,v\) in one mesh interval, interpolation gives a fourth moment
at most \(C(n|v-u|)^4/n^2\le C|v-u|^2\). For different mesh intervals,
split the increment into the two end pieces and the intervening grid
increment. The inequality
\(|x+y+z|^4\le27(|x|^4+|y|^4+|z|^4)\) then gives
\[
 \E|\widetilde X_n(v)-\widetilde X_n(u)|^4\le C|v-u|^2
 \qquad(0\le u<v\le1).
\]
Since \(\widetilde X_n(0)=0\), the Kolmogorov tightness criterion
gives tightness in \(C([0,1],\R^2)\).

Adding a site to \(R\) increases \(V_A(R)\) by at most \(|A|\).
The absolute jumps of the centered processes before normalization
are therefore bounded by \(2\) for \(V\) and by
\(2\sum_A|b_A|\,|A|\) for \(F\). In particular, deterministically,
\begin{equation}\label{eq:interpolate}
 \|X_n-\widetilde X_n\|_\infty\le C/\sqrt n .
\end{equation}

\subsection{Independent blocks and the Gaussian limit}

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
The variance and mixed covariance assertions follow from
Lemma~\ref{lem:dyadic} and Proposition~\ref{prop:mixed}.
Fix \(0=t_0<t_1<\cdots<t_r\le1\) and put
\(i_j=\lfloor nt_j\rfloor\), \(\delta_j=t_j-t_{j-1}\).
We use a number of blocks tending to infinity slowly enough that the
losses for the range are negligible on its logarithmically enlarged
scale. For large \(n\), let \(k=\lfloor\sqrt{\log n}\rfloor\) and put
\[
 b_{j,p}=i_{j-1}+\left\lfloor\frac{p(i_j-i_{j-1})}{k}\right\rfloor,
 \qquad 0\le p\le k .
\]
For \(1\le p\le k\), write \(u=b_{j,p-1}\), \(v=b_{j,p}\),
\(m_{j,p}=v-u\), and set
\[
 Y_{j,p}=\left(\frac{\cen{V[u,v]}}{\sqrt{n\log n}},
               \frac{\cen{F[u,v]}}{\sqrt n}\right).
\]
All these vectors are independent within a row, since their increment
sets are disjoint. Uniformly over the blocks,
\(m=m_{j,p}=n\delta_j/k+O(1)\to\infty\) and
\(\log m/\log n\to1\).

For each \(U=V,F\), telescoping yields
\[
 \cen U_{i_j}-\cen U_{i_{j-1}}
 =\sum_{p=1}^k
     \left(\cen{U[b_{j,p-1},b_{j,p}]}
            -\cen{\Delta U[0,b_{j,p-1},b_{j,p}]}\right).
\]
Each block is merged with the entire path preceding it. By the
triangle inequality and \eqref{eq:loss4}, the sum of centered losses
for \(V\) has second norm at most \(Ck\sqrt{1+n/k}=O(\sqrt{nk})\).
For \(F\), \eqref{eq:loss2} gives \(Ck(1+n)^{3/8}\).
After normalization the two bounds are \(O(\sqrt{k/\log n})\)
and \(O(kn^{-1/8})\), respectively. Both vanish. Thus
\begin{equation}\label{eq:approx}
 X_n(t_j)-X_n(t_{j-1})-\sum_{p=1}^k Y_{j,p}
 \longrightarrow 0\quad\text{in }L^2
\end{equation}
jointly for \(1\le j\le r\).

Put \(\Sigma=\diag(\sigma^2,\nu_b^2)\). By
Lemmas~\ref{lem:dyadic} and~\ref{lem:range} and
Proposition~\ref{prop:mixed}, uniformly in \(j,p\),
\[
 \frac{n}{m}\Cov(Y_{j,p})=
 \begin{pmatrix}
  \dfrac{\Var(V_m)}{m\log n} &
  \dfrac{\Cov(V_m,F_m)}{m\sqrt{\log n}}\\[6pt]
  \dfrac{\Cov(V_m,F_m)}{m\sqrt{\log n}} &
  \dfrac{\Var(F_m)}{m}
 \end{pmatrix}
 \longrightarrow\Sigma .
\]
Here \(\Cov(Y_{j,p})\) denotes the covariance matrix.
Since \(\sum_p m_{j,p}/n\to\delta_j\), the covariance matrix of
each interval sum tends to \(\delta_j\Sigma\). Lemma~\ref{lem:fourth}
also gives
\[
 \sum_{j,p}\E|Y_{j,p}|^4
 \le C\sum_{j,p}(m_{j,p}/n)^2
 \le C\max_{j,p}(m_{j,p}/n)=O(1/k).
\]

For fixed \(\lambda_1,\ldots,\lambda_r\in\R^2\), the independent
centered variables \(\lambda_j^{\mathsf T}Y_{j,p}\) have total
variance tending to \(\sum_j\delta_j\lambda_j^{\mathsf T}\Sigma\lambda_j\).
If this limit is positive, the preceding fourth moment bound gives
Lyapunov's condition. If the limit is zero, the sum converges to zero
in \(L^2\). By the Cram\'er--Wold device and \eqref{eq:approx},
the increments converge jointly to a centered Gaussian vector with
covariance matrix \(\diag(\delta_1\Sigma,\ldots,\delta_r\Sigma)\).
The increments on disjoint intervals are independent, as are the two
coordinates. Summing the increments identifies the finite-dimensional
limits as those of \((\sigma W_1,\nu_b W_2)\).

By \eqref{eq:interpolate}, the interpolations have the same
finite-dimensional limits. Tightness implies convergence in
\(C([0,1],\R^2)\), since evaluation at rational times determines the
law there. The inclusion of this space in \(D([0,1],\R^2)\) with
the \(J_1\) topology is continuous by the identity time change.
Equation~\eqref{eq:interpolate} and Slutsky's theorem transfer the
convergence to \(X_n\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By \eqref{eq:boundary} and \eqref{eq:a}, \(D=F_b\) for coefficients
satisfying \(m_2(b)=0\). Theorem~\ref{thm:finite} applies with
\(\nu_b=\tau\), which is strictly positive by Lemma~\ref{lem:positive}.
Lemma~\ref{lem:range} gives the stated range variance.
\end{proof}

\bibliographystyle{plain}
\bibliography{refs}

@article{AsselahSchapira,
  author  = {Asselah, Amine and Schapira, Bruno},
  title   = {Boundary of the range of transient random walk},
  journal = {Probability Theory and Related Fields},
  volume  = {168},
  year    = {2017},
  pages   = {691--719},
  doi     = {10.1007/s00440-016-0722-4},
  note    = {\href{https://arxiv.org/abs/1507.01031}{arXiv:1507.01031}}
}

@misc{BaccaraIshak,
  author = {Baccara, Maxence and Ishak, Joelle},
  title  = {Fluctuations of the planar random walk sausage},
  year   = {2026},
  note   = {\href{https://arxiv.org/abs/2610.23432}{arXiv:2610.23432}}
}

@article{CsakiHu,
  author  = {Cs{\'a}ki, Endre and Hu, Yueyun},
  title   = {Strong approximations of three-dimensional {Wiener} sausages},
  journal = {Acta Mathematica Hungarica},
  volume  = {114},
  year    = {2007},
  pages   = {205--226},
  doi     = {10.1007/s10474-006-0525-7},
  note    = {\href{https://arxiv.org/abs/math/0405413}{arXiv:math/0405413}}
}

@article{JainPruitt,
  author  = {Jain, Naresh C. and Pruitt, William E.},
  title   = {The range of transient random walk},
  journal = {Journal d'Analyse Math{\'e}matique},
  volume  = {24},
  year    = {1971},
  pages   = {369--393},
  doi     = {10.1007/BF02790380},
  note    = {\href{https://doi.org/10.1007/BF02790380}{doi:10.1007/BF02790380}}
}

@article{vanWijlandHilhorst,
  author  = {van Wijland, F. and Hilhorst, H. J.},
  title   = {Universal fluctuations in the support of the random walk},
  journal = {Journal of Statistical Physics},
  volume  = {89},
  year    = {1997},
  pages   = {119--134},
  doi     = {10.1007/BF02770757},
  note    = {\href{https://arxiv.org/abs/cond-mat/9611202}{arXiv:cond-mat/9611202}}
}
\end{document}